\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,graphicx,xcolor}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Simultaneous crossings of elliptic curve prime products},
 pdfsubject={Oscillation in the original Birch and Swinnerton-Dyer product and recovery of local traces}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ee}{\mathrm e}
\newcommand{\eu}{\gamma_{\mathrm{Eu}}}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\near}[1]{\left\lfloor #1\right\rceil}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\meas}{\operatorname{meas}}
\begin{document}
\begin{center}
{\fontsize{16}{20}\selectfont\bfseries Simultaneous crossings of elliptic curve prime products\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
For any finite list of elliptic curves over \(\Q\), we prove that there
are arbitrarily large cutoffs \(x_-<x_+\) with \(x_+/x_-\to1\) such that
every Birch and Swinnerton-Dyer prime product on the list lies below
its prediction at \(x_-\) and above it at \(x_+\).
On both sides the relative deviations are asymptotic in magnitude to
\((\log\log\log x)/\log x\). This quantifies an oscillation
discussed by Kuo and Murty.

We also prove that rounding logarithms of products over distant primes
recovers the local traces at small primes, and hence the point counts at
good primes. A single width works for every curve on the list and every
prime up to a growing bound, at many scales simultaneously. Both results
use OpenAI's proof of the Riemann hypothesis for elliptic curves over \(\Q\).
\end{abstract}

\section{Two crossings in the same interval}

For an elliptic curve \(E/\Q\), count its points modulo each good prime
\(p\), including the point at infinity. Divide each count by \(p\) and
multiply the results up to \(x\). Omitting the finitely many bad factors,
the prediction of Birch and Swinnerton-Dyer \cite[pp.~79--81, (A)]{BSD} is
\[
 P_E(x)=\prod_{\substack{p\le x\\p\nmid N_E}}\frac{\#E(\F_p)}p
          \ \sim\ C_E(\log x)^{r_E},
\]
where \(N_E\) is the conductor and \(r_E\) is the rank. The authors
reported that oscillations made it hard to estimate \(C_E\) from the
product. Can the product eventually stay on one side of its prediction?
What if we follow several curves at once?

Consider \(E_d\colon y^2=x^3-d^2x\) for \(d=1,5\). One prediction is
approximately \(2.15741\), the other \(1.13085\log x\). Divide each
product by its own prediction. Here is a short interval chosen to show
both ratios moving from below one to above one.
\begin{center}
\includegraphics[width=\linewidth]{crossing.pdf}
\end{center}
\noindent
The lines join samples at consecutive primes. Both ratios start near
\(0.981\) and finish above \(1.018\), although \(x\) increases by less
than one percent. In this interval \(E_1\) first exceeds its prediction
at \(1{,}656{,}841\) and \(E_5\) at \(1{,}663{,}873\).
Section~\ref{sec:check} gives the calculation.
Theorem~\ref{th:cross} gives simultaneous crossings arbitrarily far out
for any fixed number of curves. Both the relative interval length and
the guaranteed deviations tend to zero.

The same construction lets us count the points of \(E_1\) modulo \(5\)
using only good primes in a narrow interval around five times a suitably
chosen large number. Theorem~\ref{th:recovery} gives the rounding rule.

\subsection{The prediction and the crossing theorem}

Write \(L(E,s)\) in the normalization with center \(1\). At a good prime
put \(a_E(p)=p+1-\#E(\F_p)\). At a bad prime use \(1,-1,0\) for split
multiplicative, nonsplit multiplicative and additive reduction, respectively.
With \(\eu\) denoting Euler's constant, set
\begin{equation}\label{eq:norm}
 r_E=\ord_{s=1}L(E,s),\qquad
 L_E^*=\frac{L^{(r_E)}(E,1)}{r_E!},\qquad
 C_E=\frac{\sqrt2\,\ee^{r_E\eu}}
 {L_E^*\prod_{p\mid N_E}(1-a_E(p)/p)}.
\end{equation}
This is Goldfeld's constant \cite{Gold}, in the normalization explained
by Conrad \cite[Theorem~1.1]{Conrad}, adjusted to omit the bad primes.
Write \(R_E(x)=P_E(x)/(C_E(\log x)^{r_E})\).

\paragraph{The zeros and the rank.}
OpenAI \cite[Theorem~1.1]{RH} proves that for every elliptic curve
\(E/\Q\), all zeros of its completed \(L\)-function have real part \(1\).
The Euler product is positive for real \(s>3/2\), so \(L(E,s)>0\)
for all real \(s>1\) by continuity and nonvanishing. Hence \(L_E^*>0\).
The companion theorem \cite[Theorem~1.1]{Rank} identifies \(r_E\)
with the Mordell--Weil rank in the original prediction. We assume
neither the prime-product asymptotic nor any restrictions on the
multiplicities or rational relations of the zero ordinates.

\begin{theorem}[Simultaneous crossings]\label{th:cross}
Fix a nonempty finite list of elliptic curves over \(\Q\).
There are arbitrarily large pairs \(x_-<x_+\) with \(x_+/x_-\to1\)
such that, for every curve on the list,
\begin{equation}\label{eq:relative}
 R_E(x_\pm)=1\ \pm\ (1+o(1))\frac{\log\log\log x_\pm}{\log x_\pm}.
\end{equation}
More precisely, take any sufficiently large \(X\). There are
\((\log X)^{1-o(1)}\) distinct positive integers \(q\) for which one
can take \(x_\pm=\exp(q\pm t)\) with \(t>0\),
\[
  \exp\big(\sqrt{\log X}\big)\le x_-<x_+\le X,\qquad
  \frac{x_+}{x_-}-1\ll\frac{(\log\log\log X)^6}{\log\log X}.
\]
\end{theorem}

The scale \(X\) is a search bound. A pair of this size in every
\([X,2X]\) would be a stronger assertion. The deviations in
\eqref{eq:relative} tend to zero, so these crossings are compatible with
the original conjecture. They exclude a relative error
\(o((\log\log\log x)/\log x)\) valid for every large \(x\).

\subsection{What the same cutoffs tell us about small primes}

We can choose the centers \(\ee^q\) in Theorem~\ref{th:cross} so
that \(a_E(p)\) can be read off twice, once near \(p\ee^q\) and once
near \(\ee^q/p\). All primes used in either calculation tend to infinity.

For a center \(z\) and a logarithmic half-width \(v\) put
\[
  P_E(z;v)=\frac{P_E(z\ee^v)}{P_E(z\ee^{-v})}
      =\prod_{\substack{z\ee^{-v}<\ell\le z\ee^v\\\ell\nmid N_E}}
                      \frac{\#E(\F_\ell)}{\ell}.
\]
Here is a small example found by search. Take \(E_1\), \(q=10\),
\(v=0.0485\) and \(p=5\). For each band multiply the logarithm of its
product by \(-pq/\log p\). The endpoints shown are rounded down.
\[
\begin{array}{crrr}
 z & \text{Primes used} & P_{E_1}(z;v) & \text{Scaled logarithm}\\ \hline
 \ee^{10}/5 &4{,}196<\ell\le4{,}624 &1.051212 &-1.551586\\
 5\ee^{10} &104{,}918<\ell\le115{,}605 &1.078373 &-2.344084
\end{array}
\]
Both numbers round to \(-2\), giving \(5+1-(-2)=8\) points.
The choice of scale matters. With the same \(q,v\), the band around
\(3\ee^{10}\) gives \(-2\) after rounding, whereas \(a_{E_1}(3)=0\).
See \texttt{checks/bands.py} in the paper directory.

Write \(\near{u}\) for the nearest integer to \(u\).
\newpage
\begin{theorem}[Recovery of the local traces]\label{th:recovery}
Let the integer \(M=M(X)\) tend to infinity with
\[
                  M^3\log\log\log X=o(\log\log X).
\]
The \((\log X)^{1-o(1)}\) integers \(q\) in Theorem~\ref{th:cross} can
be chosen with a common offset \(t\) and a common width
\(v\in J=[1/(8M),1/(4M)]\) such that
\begin{equation}\label{eq:round}
  a_E(p)=
  \near{-\frac{pq}{\log p}\log P_E(\ee^q p^{\,\pm 1};v)}
\end{equation}
simultaneously for both signs, every curve on the list and every prime
\(p\le M\), including the primes of bad reduction.
The bands indexed by \((q,p,\pm)\) are pairwise disjoint and lie below
\(X\). For each selected \(q\), \eqref{eq:round} recovers all these
traces for a proportion \(1-o(1)\) of the widths in \(J\).
\end{theorem}

Thus we can use a single width even at different scales. It may differ
from the offset \(t\) used to see the crossings. Given \(q,v\), recovery
requires neither the rank nor the leading coefficient. We give no
efficient procedure for finding \(q\).

\subsection{How the two conclusions are related}\label{sec:story}

For \(E_1\), the crossings and the count modulo \(5\) come from two
features of one function, a singularity at zero and a jump at \(\log 5\).
To see them, put \(y=\log x\) and scale the logarithmic error by \(y\),
\[
                    Z_E(y)=y\log R_E(\ee^y).
\]
Almost everywhere this equals a sum of sine waves \(U_E(y)\) up to
\(O_E(1/y)\). Their frequencies are the ordinates of the noncentral
zeros. The sum is odd. On the positive axis we use the representative
given by the prime powers in \eqref{eq:exact}. Before the first prime,
\[
 U_E(t)=-r_Et-B_E-\log(1-\ee^{-t}),\qquad
 B_E=\log(2\pi/\sqrt{N_E})+\eu,\qquad 0<t<\log 2.
\]
Every curve therefore gives the same leading term \(\log(1/t)\) just
to the right of zero and its negative just to the left. At \(\log p\)
the right limit minus the left limit is \(-a_E(p)\log p/p\). At
\(\log 5\) this is \(2\log(5)/5\) for \(E_1\) and zero for \(E_5\),
which has additive reduction at \(5\). A vanishing step simply means
that the rounding rule must recover zero. Oddness gives the same
difference at \(-\log p\), explaining both signs in \eqref{eq:round}.

A long translation \(q\) brings many waves back into phase for all
curves. Near zero we need the error from the remaining waves to be small
even on a shrinking interval. At \(\log p\) the error in the step must stay
below half a unit after scaling by \(p/\log p\). A mean square bound on every unit
interval does both jobs if we exploit the separation of the steps.

For a single curve we also prove a symmetric limiting law with full
support for \(Z_E\) and estimate dyadic means of \(R_E\) and its reciprocal
(Corollary~\ref{cor:law} and Theorem~\ref{th:mean}).

\subsection{Earlier work}

Kuo and Murty \cite[p.~332 and \S4]{KM} write the running
coefficient as \(c(x)=P_E(x)/(\log x)^{r_E}\). They draw attention
to its observed oscillation. Assuming the original asymptotic, they
prove an oscillation theorem for a related remainder, with oscillation
in their Theorem~4 meaning failure of eventual monotonicity.
Theorem~\ref{th:cross} gives excursions on both sides of the specified
constant \(C_E\) for \(c(x)\) itself. Sheth
\cite[Theorem~B and \S3]{Sheth} deduced from elliptic RH that the
ratio tends to one off a set of finite logarithmic measure, with bad
factors included. Theorem~1.1 of \cite{RH} now makes this conclusion
unconditional.

OpenAI \cite[Corollary~16.1]{Rank} gives an asymptotic without exceptions for
a weighted sum over prime powers. Our product gives each good prime
up to the cutoff its full weight.

Following Littlewood \cite{Littlewood} (see \cite[\S3]{Tit}), we
look on opposite sides of an approximate return of the zero phases. For the ordinary Mertens product,
see Diamond and Pintz \cite[Theorem~1.1]{DP} and Lamzouri
\cite[Theorem~1.1]{Lam}. Kaczorowski and Ramar\'e
\cite[Theorem~1(d,e)]{KR} established almost periodicity in Stepanov
mean square for explicit-formula errors, including the case of newforms.
Their zero coefficients involve \(1/(1/2+i\gamma)\) in unitary
normalization. Here the central normalization gives \(1/(i\gamma)\).
The difference at nonzero ordinates is absolutely summable.
We find common returns precise enough to measure the size of the
singularity and round a growing list of jumps exactly.

\section{The logarithm of the sharp product}\label{sec:shape}

Fix one curve and suppress its subscript. Write \(N=N_E\) and \(r=r_E\).
By modularity \cite[Theorem~A]{BCDT} the completion
\[
 \Lambda(E,s)=\left(\frac{\sqrt N}{2\pi}\right)^s
                     \Gamma(s)L(E,s)
\]
is entire of order one and is even or odd about \(s=1\).
By \cite[Theorem~1.1]{RH} its zeros are \(1+i\gamma\) with
\(\gamma\in\R\). Counting zeros with multiplicity, we prove
\begin{equation}\label{eq:shape}
 Z(y)=U(y)+O_E(1/y),\qquad
 U(y)=2\sum_{\gamma>0}\frac{\sin(\gamma y)}{\gamma}
\end{equation}
almost everywhere for \(y\ge2\). The series is interpreted in local
mean square. This convention lets us translate intervals without
choosing endpoint values at prime powers.

\subsection{Local control of the zero sum}

\begin{lemma}\label{lem:tail}
Uniformly in real \(b\) and \(T\ge2\), the truncation \(U_{\le T}\)
at \(0<\gamma\le T\) satisfies
\begin{equation}\label{eq:tail}
       \int_b^{b+1}|U(y)-U_{\le T}(y)|^2\dd y
             \ll_E \frac{\log^2(2T)}{T}.
\end{equation}
The full series is bounded in mean square on unit intervals and has
a bounded primitive.
\end{lemma}

\begin{proof}
We use the usual zero counts (compare \cite[Theorem~3.1]{Sheth})
\begin{equation}\label{eq:zeros}
 \#\{0<\gamma\le T\}=\frac T\pi\log T+O_E(T),\qquad
 \#\{\gamma\in[j,j+1)\}\ll_E\log(2+|j|).
\end{equation}
To check the leading coefficient, take the real part of the logarithmic
derivative of the completion at \(2+iu\). Pairing the zeros about the
center, Stirling's formula and absolute convergence there give
\[
 \sum_\gamma\frac{1}{1+(u-\gamma)^2}=\log(2+|u|)+O_E(1),
\]
including the central zeros. This proves the local bound. Integrate
from \(0\) to \(T\). Replacing the integral of each kernel by
\(\pi\mathbf 1_{0<\gamma\le T}\) costs \(O_E(\log^2(2T))\) in total.
Indeed for \(|\gamma|\le2T\) the individual error is
\(O((1+|\gamma|)^{-1}+(1+|T-\gamma|)^{-1})\), and farther out it is
\(O(T/\gamma^2)\). Sum by unit intervals using the local bound.
Dividing by \(\pi\) gives the first estimate.

Here is the local estimate behind \eqref{eq:tail}. In a finite sum
\(V(y)=\sum_\gamma c_\gamma\ee^{i\gamma y}\) let \(b_j\) be the sum
of \(|c_\gamma|\) in \([j,j+1)\). Then
\begin{equation}\label{eq:block}
                 \int_b^{b+1}|V(y)|^2\dd y\ll\sum_{j\in\Z} b_j^2 .
\end{equation}
Indeed, majorize the interval indicator by a translate of a fixed
smooth nonnegative function of compact support. Its Fourier transform
decays quadratically or faster. After expansion, blocks \(j,k\)
contribute at most a constant times \(b_jb_k/(1+(j-k)^2)\).
Use \(2b_jb_k\le b_j^2+b_k^2\) and sum. This is a local version of
the mean square argument used for high zeros in
\cite[Lemma~3.3 and Theorem~3.4]{Sheth}.

For the sine series \(b_j\ll_E\log(2+|j|)/(1+|j|)\). Summing the
squares above \(T\) gives the Cauchy criterion uniformly in \(b\)
and proves \eqref{eq:tail}. The primitive
\(-2\sum_{\gamma>0}\cos(\gamma y)/\gamma^2\) converges absolutely
and uniformly.
\end{proof}

\subsection{Where the singularity and the jumps come from}

At a good prime write \(a(p)=2\sqrt p\cos\theta_p\). Put
\[
 b(p^k)=
 \begin{cases}
  2\cos(k\theta_p),&p\nmid N,\\
  (a(p)/\sqrt p)^k,&p\mid N,
 \end{cases}
 \qquad S(t)=-\sum_{p^k\le\ee^t}\frac{b(p^k)\log p}{p^{k/2}}.
\]
In particular, the step of \(S\) at \(\log p\) has the same formula
at every prime, including the bad ones. Throughout, one may use either
endpoint convention in identities that hold almost everywhere.

\begin{lemma}\label{lem:explicit}
For almost every \(t>0\),
\begin{equation}\label{eq:exact}
             S(t)=rt+B+U(t)+g(t),\qquad g(t)=\log(1-\ee^{-t}).
\end{equation}
\end{lemma}

\begin{proof}
This is the derivative of the integrated formula of Suzuki
\cite[\S3.1 and Theorem~4.1]{Suzuki} specialized to this completion.
See also \cite[proof of Lemma~11.13]{RH}.
We give a direct transform argument to fix the sign at a jump.

For real \(z>1/2\), absolute convergence gives
\[
  \int_0^\infty \ee^{-zt} S(t)\dd t
    =\frac1z\frac{L'}{L}(E,1+z)
    =\frac{r}{z^2}+\frac{B}{z}
       +\sum_{\gamma>0}\frac{2}{z^2+\gamma^2}
       -\sum_{k\ge1}\frac{1}{k(k+z)}.
\]
For the second equality use the Hadamard product centered at \(1\).
After removal of \(z^r\) the completion is even in \(z\), so pairing
opposite zeros leaves no linear exponential factor. Removing the
gamma factor uses
\(\Gamma'(1+z)/\Gamma(1+z)=-\eu+\sum_{k\ge1}z/(k(k+z))\).
The last sum with its minus sign is the transform of \(g\).
Lemma~\ref{lem:tail} permits the transform of the sine series term by
term, by summing the errors over successive unit intervals with an
exponential weight. Uniqueness of Laplace transforms gives the claim.
\end{proof}
\subsection{From prime powers to primes}

There are two changes of weight between \(S(y)\) and \(\log P(\ee^y)\).
First divide the summand at a prime power by the logarithm of that
power. Then replace the restriction on the power by a restriction on
the prime. The second step produces the factor \(\sqrt2\).

\begin{proposition}\label{prop:sharp}
Equation~\eqref{eq:shape} holds for the good-prime product with
the constant in \eqref{eq:norm}.
\end{proposition}
\begin{proof}
For the first step put
\[
 D(y)=-\sum_{p^k\le\ee^y}\frac{b(p^k)}{k p^{k/2}}
     =\frac{S(y)}y+\int_0^y\frac{S(t)}{t^2}\dd t.
\]
Use \eqref{eq:exact} above a fixed positive lower limit. The term
\(B/y\) cancels the upper endpoint contribution of \(B\) in the
integral. The tail integral of \(U(t)/t^2\) is \(O_E(y^{-2})\)
by integration by parts with the bounded primitive in
Lemma~\ref{lem:tail}. The function \(g\) decays exponentially.
Consequently for some real \(c\),
\begin{equation}\label{eq:D}
 D(y)=r\log y+c+U(y)/y+O_E(y^{-2})\qquad\text{a.e. on }[2,\infty).
\end{equation}

To identify \(c\), take the Laplace transform once more. For
\(\Re s>1/2\) the Euler product gives
\[
     s\int_0^\infty \ee^{-sy}D(y)\dd y=-\log L(E,1+s).
\]
The left side is holomorphic for \(\Re s>0\) by
\eqref{eq:D} and Lemma~\ref{lem:tail}. Since \(L(E,1+s)\) has no zeros
there \cite[Theorem~1.1]{RH}, its logarithm admits a branch on this
half-plane that is real for \(s>0\). As real \(s\downarrow0\), the term \(U(y)/y\) on \(y\ge2\)
contributes \(O_E(s\log(2/s))\), on summing over unit intervals.
Since \(s\int_0^\infty \ee^{-sy}\log y\dd y=-\log s-\eu\),
comparison at the center gives \(c=r\eu-\log L_E^*\).

For the second step initially include the bad Euler factors. We need
all powers with \(p\le\ee^y<p^k\). For \(k\ge3\) their total contribution
is \(O(\ee^{-y/6})\). For \(p>\ee^{y/3}\) sum \(O(p^{-3/2})\).
Each smaller prime contributes a geometric tail of size \(O(\ee^{-y/2})\).
The squares contribute, for large \(y\),
\begin{equation}\label{eq:squares}
 -\frac12\sum_{\ee^{y/2}<p\le\ee^y}\frac{a(p)^2/p-2}{p}
                 =\frac12\log 2+O_E\big(\ee^{-c_E\sqrt y}\big)
\end{equation}
with \(c_E>0\). Compare \cite[Example~4.7 and Remark~4.8]{Conrad}.
We give the error estimate since an unspecified \(o(1)\) would
obscure the oscillations.

Apply Kaneko and Thorner \cite[Theorem~2.5]{KT} to the unitary
newform representation paired with its contragredient. The pole is
simple and the representation is fixed, so a possible term \(x^\beta\)
with \(\beta<1\) is absorbed into the error. At a good prime the
Rankin--Selberg logarithmic derivative has prime coefficient \(a(p)^2/p\).
The higher powers have coefficients bounded by four before multiplication
by \(\log p\), and contribute \(O(\sqrt x\log^2 x)\) up to \(x\).
The finitely many bad primes contribute \(O_E(\log x)\) by temperedness
of the local factors. Thus
\[
  \sum_{\substack{p\le x\\p\nmid N}}\frac{a(p)^2}p\log p
                    =x+O_E\big(x\ee^{-c_E\sqrt{\log x}}\big).
\]
Combine this with the classical prime number theorem with its
zero-free-region error and use partial summation with weight
\(1/(p\log p)\). The main integral for \eqref{eq:squares} is
\(\frac12\int_{\ee^{y/2}}^{\ee^y}\dd u/(u\log u)\). We may decrease
\(c_E\) in the error.

Finally subtract \(\sum_{p\mid N}\log(1-a(p)/p)\) to remove the bad
factors. Inserting these corrections into~\eqref{eq:D} and multiplying
the logarithmic error by \(y\) proves~\eqref{eq:shape}.
\end{proof}

\section{A common translation for all the curves}\label{sec:returns}

The more frequencies we retain, the more finely we can resolve the
steps at primes, but the fewer common returns we can guarantee. Put
\(Y=\log X\), \(Q=\log Y\) and choose a truncation height \(T\) with
\begin{equation}\label{eq:param}
 \frac{Q}{(\log Q)^2}\le T,\qquad T\log T=o(Q),\qquad
 \eps=\frac{\log T}{\sqrt T},\qquad h=\frac{(\log T)^4}{T}.
\end{equation}
The lower endpoint suffices for Theorem~\ref{th:cross}. We allow
larger \(T\) to recover more traces in Theorem~\ref{th:recovery}.
Throughout this range \(\log T\sim\log Q\). The implicit constants
may depend on the fixed list of curves.

Discarding frequencies above \(T\) costs \(O(\eps)\) in \(L^2\) on a
unit interval. On an interval of length \(h\) the root mean square
error is then \(O(\eps/\sqrt h)=O(1/\log T)\). The upper restriction
on \(T\) leaves enough integers \(q\) to approximate all retained phases.

\begin{lemma}[Common returns]\label{lem:returns}
There are \(Y^{1-o(1)}\) integers \(q\) in
\([\sqrt Y+1,Y-2\log T]\) such that, for every curve on the list,
\begin{equation}\label{eq:recurrence}
 \sup_{b\in\R}\int_b^{b+1}|U_E(q+t)-U_E(t)|^2\dd t\ll\eps^2.
\end{equation}
\end{lemma}
\begin{proof}
At a frequency \(\gamma>0\) the coefficient in the zero sum is
of size \(1/\gamma\). Hence we can tolerate a phase error proportional
to \(\gamma/T\). This choice keeps the coefficient error \(O(1/T)\)
while saving on the number of simultaneous approximations.

For each positive ordinate \(\gamma\le T\) of each curve partition the
circle into \(\lceil T/\gamma\rceil\) equal arcs. For the integers
\(0\le n\le\lfloor Y\rfloor\), record the arcs containing the phases
\(\ee^{i\gamma n}\). The logarithm of the number of possible records
is at most
\[
  \sum_E\sum_{0<\gamma\le T}\log(2T/\gamma)
                 \ll T\log T=o(\log Y).
\]
Indeed, the block \(T/2^{j+1}<\gamma\le T/2^j\) has
\(O((T/2^j)\log(2T))\) entries by \eqref{eq:zeros}, with the constant
enlarged for the finitely many zeros below one. Each entry costs
\(O(j+1)\) in the sum.

In the largest class of equal records subtract its least member from
each member. This gives \(Y^{1-o(1)}\) distinct differences. Removing
at most \(O(\sqrt Y+\log T)\) outside the stated range leaves the
claimed count. Every remaining \(q\) satisfies
\(\abs{\ee^{i\gamma q}-1}\le2\pi\gamma/T\) at every recorded ordinate.
By \eqref{eq:block} the squared norm of the difference of the two
truncated sums on any unit interval is
\[
 \ll\sum_{0\le j\le T}\left(\frac{\log(2+j)}{T}\right)^2
          \ll\eps^2.
\]
Apply \eqref{eq:tail} to both omitted tails. No independence of phases
is required.
\end{proof}

To compare the two ends of a band, divide both products by the
prediction at the center \(\ee^q\). This removes the rank term from
the profile we want to read. Write
\begin{equation}\label{eq:W}
 W_{E,q}(t)=q\log\frac{P_E(\ee^{q+t})}{C_E q^{r_E}},\qquad
 F_E(t)=U_E(t)+r_Et.
\end{equation}
The function \(F_E\) is odd. By \eqref{eq:exact} it is given on \(t>0\)
by
\begin{equation}\label{eq:profile}
             F_E(t)=S_E(t)-B_E-g(t).
\end{equation}
The added \(r_Et\) cancels the linear term in \(U_E(t)\).

\begin{proposition}[Shape of the translated product]\label{prop:translation}
For each \(q\) in Lemma~\ref{lem:returns} and every interval
\(I\subset[-\log T,\log T]\) of length at most one,
\begin{equation}\label{eq:window}
                \int_I |W_{E,q}(t)-F_E(t)|^2\dd t\ll\eps^2 .
\end{equation}
\end{proposition}
\begin{proof}
The exact identity
\[
 W_{E,q}(t)=\frac{q}{q+t}Z_E(q+t)+r_E q\log(1+t/q)
\]
explains the linear term in \(F_E\). On \(I\), replacing \(Z_E(q+t)\)
by \(U_E(t)\) costs \(O(\eps+1/q)\) in \(L^2\) by
\eqref{eq:shape} and \eqref{eq:recurrence}. The norm of \(U_E\) there
is bounded. Replacing \(q/(q+t)\) by one and \(q\log(1+t/q)\) by \(t\)
therefore costs \(O((\log T)^2/q)=o(\eps)\).
\end{proof}

\newpage
\section{Reading the singularity and the jumps}

\subsection{Crossings and their offsets}

\begin{proof}[Proof of Theorem~\ref{th:cross}]
For each \(q\) given by Lemma~\ref{lem:returns}, use
Proposition~\ref{prop:translation} on \([h,2h]\) and its reflection.
For a proportion \(1-O(1/\log T)\) of \(t\in[h,2h]\), all the
errors in both signs for all the curves are at most
\((\log T)^{-1/2}\). This follows by Chebyshev's inequality since
\(\eps^2/h=1/\log^2 T\).
There are no prime powers before \(2\). Thus \eqref{eq:profile} gives
\begin{equation}\label{eq:offset}
       W_{E,q}(\pm t)=\pm\big(\log(1/t)-B_E\big)+o(1)
\end{equation}
on this common set. Replacing \(W_{E,q}(\pm t)\) by \(Z_E(q\pm t)\)
changes this by \(o(1)\), since \(t=o(1)\) and
\(t\log(1/t)/q=o(1)\).

Uniformly for the \(q,t\) in question,
\[
 \log(1/t)\sim\log T\sim\log\log Y
             \sim\log\log(q\pm t)=\log\log\log x_\pm .
\]
Divide by \(q\pm t\) and exponentiate to obtain~\eqref{eq:relative}.
The range of \(q\) ensures both cutoff bounds. Finally,
\(\ee^{2t}-1\ll h\ll(\log Q)^6/Q\) by \eqref{eq:param}.
\end{proof}

The common leading term hides a distinction between the curves.
For any two of them, subtracting \eqref{eq:offset} gives
\[
 (q\pm t)\log\frac{R_{E_i}(x_\pm)}{R_{E_j}(x_\pm)}
          =\pm\frac12\log\frac{N_{E_i}}{N_{E_j}}+o(1).
\]
Consequently curves with distinct conductors appear in reverse order
of conductor just before the crossing and in order of conductor just
after it, when ranked by their observed-to-predicted ratios.

\subsection{Recovering the traces}

The step at \(\log p\) is an integer multiple of \((\log p)/p\).
For \(p\le M\) we multiply by \(p/\log p\ll M/\log M\) to make
consecutive multiples one unit apart. We also restrict the width
to \(J\) to isolate a single step. Averaging over \(J\) costs a factor
\(8M\), so the mean square error is \(O(M^3\eps^2/\log^2 M)\).
To pay this cost only once for all the primes, we add the integrals
over disjoint intervals before choosing a width.

\begin{proof}[Proof of Theorem~\ref{th:recovery}]
We need \(M^3=o(T)\) while \(T\log T=o(Q)\). Since
\(M^3=o(Q/\log Q)\), the geometric mean of \(M^3\) and \(Q/\log Q\)
works after imposing the lower bound in \eqref{eq:param}. Take
\[
 T=\max\left\{\frac{Q}{(\log Q)^2},\sqrt{\frac{M^3Q}{\log Q}}\right\}.
\]
Use Lemma~\ref{lem:returns} at this height and write \(t_p=\log p\).
For \(p\le M\), every other positive integer \(n\) satisfies
\(|\log n-t_p|\ge\log(1+1/M)>1/(2M)\). Thus
\([t_p-v,t_p+v]\) contains just one logarithm of a prime power for
\(v\in J\). These intervals and their reflections are pairwise
disjoint, and all lie in \([-\log T,\log T]\) for large \(X\).
After translating by \(q\) they lie below \(Y\) and above
\(\sqrt Y-\log T\).

Suppress \(E\). For either \(\sigma\in\{-1,1\}\), the difference of
the two ideal values is
\begin{align}
 F(\sigma t_p+v)-F(\sigma t_p-v)
  &=-\frac{a(p)\log p}{p}
             -\big(g(t_p+v)-g(t_p-v)\big) \notag\\
  &=-\frac{a(p)\log p}{p}+O(v/p).\label{eq:jump}
\end{align}
Oddness gives the same difference at the negative center. The error
bound uses \(g'(t)=1/(\ee^t-1)\ll1/p\) throughout the positive interval,
also when \(p=2\).

Write \(D_q=W_{E,q}-F_E\). To compare \eqref{eq:jump} with the measured
difference put
\[
  A(v)=\sum_E\sum_{p\le M}\sum_{\sigma,\eta=\pm1}
              \frac{p^2}{\log^2p}|D_q(\sigma t_p+\eta v)|^2,
\]
where \(D_q\) in each summand refers to that curve.
Fix \(E,\sigma,\eta\) and group the primes by \(j\le t_p<j+1\).
As \(v\) runs through \(J\), the arguments of \(D_q\) in this block
sweep disjoint intervals at unit speed. They fit in at most three
unit intervals, so \eqref{eq:window} bounds the sum of the unweighted
integrals by \(O(\eps^2)\). The weight satisfies
\(p^2/\log^2p\ll\ee^{2j}/(1+j)^2\), also for \(j=0\) since \(p\ge2\).
Splitting at \(\tfrac12\log M\) and summing geometrically gives
\[
 \sum_{0\le j\le\log M}\frac{\ee^{2j}}{(1+j)^2}
       \ll M+\frac{M^2}{\log^2 M}\ll\frac{M^2}{\log^2 M}.
\]
Since \(|J|=1/(8M)\), we obtain
\begin{equation}\label{eq:budget}
 \frac{1}{|J|}\int_J A(v)\dd v
       \ll \frac{M^3\eps^2}{\log^2 M}
       =\frac{M^3}{T}\left(\frac{\log T}{\log M}\right)^2=o(1).
\end{equation}
Indeed, for \(M\le T^{1/4}\) the bound is \(O(T^{-1/4}\log^2 T)\),
and otherwise it is \(O(M^3/T)\). Put \(\rho=M^{3/2}\eps/\log M=o(1)\).
By \eqref{eq:budget} and Markov's inequality, \(A(v)\le\rho\) outside
a proportion \(O(\rho)\) of \(J\), uniformly in \(q\).
Each scaled endpoint error is at most \(\sqrt{A(v)}\).
The smooth term in \eqref{eq:jump} costs \(O(1/M)\) after scaling.

Finally the measured difference is exactly
\[
 W_{E,q}(\sigma t_p+v)-W_{E,q}(\sigma t_p-v)
           =q\log P_E(\ee^q p^\sigma;v).
\]
After multiplication by \(-p/\log p\) this is within \(o(1)\) of
the integer \(a_E(p)\), uniformly in all indices. For large \(X\)
the error is strictly less than \(1/2\), proving \eqref{eq:round}.

To separate the bands of different centers, repeatedly keep the least
available \(q\) and discard all \(q'\) with \(q<q'\le q+2\log T\).
This costs at most \(O(\log T)\) candidates per selection and leaves
\(Y^{1-o(1)}\) centers. For each retained \(q\), a proportion
\(1-o(1)\) of \([h,2h]\times J\) gives both \eqref{eq:offset} and
\eqref{eq:round}. The mean fraction of failing centers over that rectangle
is therefore \(o(1)\). Fix a pair \((t,v)\) with at most that fraction
of failures and keep the centers where it works.
\end{proof}

\paragraph{Accuracy before rounding.}
Take \(T=Q/(\log Q)^2\) and
\(M=\lfloor (T/\log^2 T)^{1/3}\rfloor\). Then
\[
 M\sim\frac{(\log\log X)^{1/3}}{(\log\log\log X)^{4/3}}.
\]
Since \(\log M\sim(\log T)/3\), the bound in \eqref{eq:budget} is
\(O(1/\log^2 T)\). For each \(q\), outside a proportion \(O(1/\log T)\)
of widths, every trace has error \(O((\log T)^{-1/2})\) before rounding.
Averaging as above gives this accuracy at all selected centers
for a common width.

\section{How often the products cross}

The preceding theorems make the deviations grow on the scale of
\(Z_E\). If we ask only to exceed a fixed threshold on that scale,
we can bound the waiting time in the logarithm of the cutoff.

\begin{proposition}\label{prop:freq}
Given \(V>0\), there are \(D>1\) and \(c>0\) such that in every
sufficiently large interval \([X,DX]\), each of the two sets
\[
 \left\{x:\ R_E(x)>1+\frac V{\log x}\ \text{for every }E\right\},
 \qquad
 \left\{x:\ R_E(x)<1-\frac V{\log x}\ \text{for every }E\right\}
\]
has Lebesgue measure at least \(cX\) in that interval.
\end{proposition}

\begin{proof}
Choose a fixed \(a\in(0,1/4)\) so small that every \(U_E(t)>V+3\)
almost everywhere on \([a,2a]\), using \eqref{eq:exact}.
On the reflected interval every \(U_E(t)<-V-3\).
Choose a fixed \(T\) large enough in \eqref{eq:tail}, and then
require all phases up to \(T\) to return sufficiently close to one.
On both intervals the integral of
\(\sum_E|U_E(q+t)-U_E(t)|^2\) can in this way be made less than
\(a/4\) on each return \(q\). Hence the inequalities hold with
margin two on at least half of each translated interval. For large
\(q\), \eqref{eq:shape} and exponentiation give the stated inequalities.

Such integer returns have bounded gaps. In the compact closure of the
two-sided integer phase orbit, finitely many translates of the open
return neighborhood by orbit points cover the group. Subtracting one
of the corresponding finitely many integers from any integer gives
a return. Thus every sufficiently long interval in log time contains
both translated intervals. Returning to \(x\) multiplies measure by
at least \(X\) on \([X,DX]\), as required.
\end{proof}

\begin{corollary}\label{cor:law}
For a single curve the values of \(Z_E\) on \([Y,Y+H]\), with
normalized Lebesgue measure, have a symmetric limiting distribution
as \(H\to\infty\), uniformly in \(Y\ge2\). Its support is all of \(\R\).
\end{corollary}

\begin{proof}
For a bounded Lipschitz test function, replacing \(Z_E\) by \(U_E\)
in the average costs \(O_E(\log(1+H)/H)\) times the Lipschitz constant.
By \eqref{eq:tail} we may approximate \(U_E\) in mean square by a
fixed trigonometric polynomial with arbitrarily small error, uniformly
for \(H\ge1\). The composition of the test function with this polynomial
is continuous in finitely many phases. Approximate it uniformly on
their torus by trigonometric polynomials. Each resulting exponential
has a limiting mean uniformly in the starting point, whether or not
frequencies coincide. The bounded second moments give tightness and
hence a probability law. The means for \(U_E\) are uniform over
\emph{all} starting points, so oddness gives symmetry by reflection.
Compare the general distribution results in \cite{KR,ANS}.

For full support fix a bounded open interval and a smaller open interval
whose closure it contains. By the proof of Proposition~\ref{prop:freq}
the values of \(U_E\) lie above and below the smaller interval
arbitrarily late. On the positive axis use the representative in
\eqref{eq:exact}. It is continuous between isolated jumps, and a
jump at \(y=k\log p\) has size at most \(2y\ee^{-y/2}\).
Eventually a jump cannot skip the smaller interval. Thus \(U_E\)
lies in it on some open interval of positive length. Translate a
subinterval of length less than one by the integer returns of bounded
gaps from Proposition~\ref{prop:freq}. These translates are disjoint.
With mean square error small enough, at least half of each translate
maps into a fixed closed subinterval of the original open interval.
A Lipschitz function supported in the open interval and equal to one
on that closed subinterval therefore has positive limiting mean.
This proves full support and allows atoms in the law.
\end{proof}

\section{Averages of the products themselves}\label{sec:means}

A small exceptional set for the logarithm can still dominate an average
after exponentiation. We give two bounds to control it. The first
bounds the measure of high values. The second uses the spacing of the
integers to limit their possible height.

\begin{theorem}\label{th:mean}
For one curve, either sign, and each fixed \(1\le s<2\pi\),
\begin{equation}\label{eq:mean}
 \left(\frac1X\int_X^{2X}|R_E(x)^{\pm1}-1|^s\dd x\right)^{1/s}
                         \ll_{E,s}\frac{1}{\log X}.
\end{equation}
More precisely, the mean of the ratio has the expansion
\begin{equation}\label{eq:second}
 \frac1X\int_X^{2X}R_E(x)\dd x
 =1+\frac1{\log X}\sum_{\gamma\ne0}
 \frac{2^{1+i\gamma}-1}{i\gamma(1+i\gamma)}X^{i\gamma}
                  +O_E\big((\log X)^{-2}\big).
\end{equation}
Here the sum runs over both signs with multiplicity. It converges
absolutely and is nonconstant as a function of \(\log X\).
\end{theorem}

\begin{proof}
Suppress \(E\). For a unit interval \(I\subset[2,\infty)\) we claim
\begin{equation}\label{eq:exception}
          \meas\{y\in I:|Z(y)|>V\}\ll_E\exp(-\sqrt{\pi V})
                  \qquad(V\ge1).
\end{equation}
By \eqref{eq:zeros} and partial summation,
\[
 \sum_{0<|\gamma|\le T}\frac1{|\gamma|}
             =\frac{(\log T)^2}{\pi}+O_E(\log T).
\]
Take \(\log T=\sqrt{\pi V}-A\) for a sufficiently large fixed \(A\)
and large \(V\). The finite sum in \eqref{eq:shape} and the error
term together have absolute value at most \(V-\sqrt V\). Chebyshev's
inequality applied to \eqref{eq:tail} gives an exceptional measure
\(O_E(\log^2(2T)/(TV))\), as claimed. Enlarge the constant for bounded
\(V\).

To turn this into a height bound, consider any \(y\) large enough,
including the logarithm of a prime. As \(t\) runs from \(y\) to
\(y+\ee^{-y/2}\), the cutoff \(\ee^t\) passes at most \(O(\ee^{y/2})\)
integers. Each new factor has logarithm \(O(\ee^{-y/2})\) by Hasse's
bound. Thus \(\log R(\ee^t)\) differs from \(\log R(\ee^y)\) by a
bounded amount. Throughout this interval,
\(\abs{Z(t)}\ge |Z(y)|-C y\) for a fixed \(C\). Applying
\eqref{eq:exception} on \([y,y+1]\) at the level \(|Z(y)|-Cy-1\),
when that level is at least one, gives
\(\ee^{-y/2}\ll_E\exp(-\sqrt{\pi(|Z(y)|-Cy-1)})\). Hence in all cases
\begin{equation}\label{eq:height}
                   |Z(y)|\le \frac{y^2}{4\pi}+O_E(y).
\end{equation}

The Taylor remainder in \(y(\exp(\pm Z(y)/y)-1)\) after its linear
term is at most \( |Z(y)|^2\exp(|Z(y)|/y)/(2y)\).
By \eqref{eq:height},
\(s|Z(y)|/y\le (s/(2\sqrt\pi)+o(1))\sqrt{|Z(y)|}\).
For \(s<2\pi\) the coefficient stays strictly below \(\sqrt\pi\).
Thus \eqref{eq:exception} bounds the integral of
\(|Z|^{2s}\exp(s|Z|/y)\) uniformly over unit intervals, by summing
over \(n\le\sqrt{|Z|}<n+1\). With \eqref{eq:shape} we obtain
\begin{equation}\label{eq:nl}
 \big\|y(R(\ee^y)^{\pm1}-1)\mp U(y)\big\|_{L^s([Y,Y+1])}
                           \ll_{E,s} 1/Y .
\end{equation}
The same tail bound and \eqref{eq:shape} give a uniform local
\(L^s\) bound for \(U\).

Substitute \(x=X\ee^t\) for \(0\le t\le\log2\) to get
\eqref{eq:mean}. For the mean itself, replace \(1/(\log X+t)\) by
\(1/\log X\) with integrated error \(O_E((\log X)^{-2})\).
The second term is then obtained by integrating the series for
\(U(\log X+t)\) against \(\ee^t\dd t\), justified by
Lemma~\ref{lem:tail}. This gives \eqref{eq:second}. The coefficients
are absolutely summable by \eqref{eq:zeros}. None vanishes and repeated
ordinates give identical coefficients. Averaging against any one
conjugate frequency isolates a nonzero coefficient, proving
nonconstancy.
\end{proof}

Equation~\eqref{eq:nl} also transfers Corollary~\ref{cor:law} to
\(y(R_E(\ee^y)-1)\). We claim no optimality for the endpoint \(2\pi\).
The original pointwise asymptotic would require \(Z_E(y)=o(y)\).
For fixed \(\delta>0\), the upper bound in \eqref{eq:exception} at
height \(\delta y\) is of order \(\exp(-\sqrt{\pi\delta y})\).
This is much larger than the length \(\ee^{-y/2}\) used in proving
\eqref{eq:height}.

In fact, \(|Z_E(t)-Z_E(y)|=o_E(y)\) uniformly for
\(|t-y|\le A\ee^{-y/2}\) for fixed \(A>0\). The cutoffs sweep
an interval of length \(H\sim2A\ee^{y/2}\) containing \(o(H)\) primes.
Indeed, for any fixed product \(D\) of the first few primes, at most
\(H\varphi(D)/D+O(D)\) integers there are coprime to \(D\).
For large \(y\) these include every prime there. Let \(y\)
tend to infinity first and then take \(D\) through the primorials,
so \(\varphi(D)/D\to0\). Hasse's bound now gives variation \(o(1)\)
in the log product, and the log prediction varies by \(o(1)\) too.
Equation~\eqref{eq:height} controls the change in the prefactor \(t\).
Even this persistence over every fixed multiple of \(\ee^{-y/2}\)
leaves open whether peaks of height \(\delta y\) occur arbitrarily late.

\clearpage
\section{Verification}\label{sec:check}

The first example requires both the rational products and bounds for
the real constants in \eqref{eq:norm}.
For \(E_d\) the conductors are \(32d^2\) for \(d=1,5\) (Cremona
labels \(32\mathrm{a}2\) and \(800\mathrm{a}1\) \cite{Data}).
All bad primes here are additive. Martin and Ono
\cite[Theorems~1--3]{MO} give the level \(32\) form
\(\eta(4z)^2\eta(8z)^2\) for the curve \(y^2=x^3+4x\),
the quotient of \(E_1\) by the subgroup generated by \((0,0)\).
The Jacobi product identities give the expansion
\[
 \left(\sum_{\substack{u\ge1\\ u\ \mathrm{odd}}}
       (-1)^{(u-1)/2}u\,z_0^{u^2}\right)
 \left(\sum_{v\in\Z}(-1)^v z_0^{4v^2}\right),
 \qquad z_0=\ee^{2\pi i z}.
\]
The form for \(E_5\) is its quadratic twist by the character modulo
\(5\). For each curve write \(a_n\) for its coefficients and
\(c=2\pi/\sqrt{N_E}\).

For completeness, put \(A(b)=\sum_{n\ge1}(a_n/n)\ee^{-bcn}\).
Splitting the Mellin integral at \(b>0\) and applying the Fricke
involution to its lower part gives \(L(E,1)=A(b)+wA(1/b)\),
where \(w\) is the functional equation sign. Comparing \(b=1\)
and \(b=2\) excludes one sign in each example. For \(d=1\) we obtain
\(w=1\) and \(L(E,1)=2A(1)>0\). For \(d=5\) we obtain \(w=-1\) and
\[
 L'(E,1)=2\sum_{n\ge1}\frac{a_n}n
                  \int_{cn}^\infty \frac{\ee^{-u}}u\dd u>0.
\]
Indeed, fix the splitting point \(b=1\) and differentiate the completed
integral with respect to \(s\) at \(s=1\). For \(w=-1\), the derivative
of \(t^{s-1}-t^{1-s}\) gives \(2\log t\). The derivative of the
completion factor multiplies \(L(E,1)=0\), and integration by parts
gives the displayed expression. The strict inequalities are certified numerically using
\(|a_n|\le\sqrt n\,\tau(n)\le 2n\) to bound the tails, where \(\tau\)
counts divisors.

Run \texttt{python3 checks/verify.py} from the paper directory with
\texttt{python-flint} installed. The script checks the coefficients
through \(997\) by point counting and the Euler recurrences, bounds
the central quantities by ball arithmetic and verifies the ratios
at both endpoints. It also checks each ratio against one through its
first upward crossing in the plot. Between primes the product is
constant and the prediction is nondecreasing, so no earlier upward
crossing in this interval is missed.

Run \texttt{python3 checks/bands.py} there to check the second
example by counting points directly at all \(1{,}526\) primes in its
three bands. The archive includes both programs and their outputs.
The certified first-page ratios, rounded to six decimal places, are
\[
\begin{array}{rcc}
 x & R_{E_1}(x) & R_{E_5}(x)\\ \hline
 1{,}654{,}157 &0.980855&0.980823\\
 1{,}670{,}597 &1.032037&1.018172
\end{array}
\]

\paragraph{Independent review.}
A separate AI auditor checked the proofs and exposition of the
12-page draft of 20 December 2026 and independently reproduced the
numerical examples. The wider range and the choice of a common pair
\((t,v)\) across centers in Theorem~\ref{th:recovery} were added after
that review. The audit took the cited external theorems as given.


\clearpage
\begin{thebibliography}{99}
\setlength{\itemsep}{5pt}

\bibitem{ANS}
A.~Akbary, N.~Ng and M.~Shahabi,
\href{https://doi.org/10.1093/qmath/hat059}{Limiting distributions of the classical error terms of prime number theory},
\emph{Q.~J. Math.} \textbf{65} (2014), 743--780.

\bibitem{BSD}
B.~J. Birch and H.~P.~F. Swinnerton-Dyer,
\href{https://doi.org/10.1515/crll.1965.218.79}{Notes on elliptic curves.~II},
\emph{J. Reine Angew. Math.} \textbf{218} (1965), 79--108.

\bibitem{BCDT}
C.~Breuil, B.~Conrad, F.~Diamond and R.~Taylor,
\href{https://doi.org/10.1090/S0894-0347-01-00370-8}{On the modularity of elliptic curves over \(\Q\). Wild 3-adic exercises},
\emph{J. Amer. Math. Soc.} \textbf{14} (2001), 843--939.

\bibitem{Conrad}
K.~Conrad,
\href{https://doi.org/10.4153/CJM-2005-012-6}{Partial Euler products on the critical line},
\emph{Canad. J. Math.} \textbf{57} (2005), 267--297.

\bibitem{Data}
J.~E. Cremona,
\href{https://github.com/JohnCremona/ecdata/blob/master/allcurves/allcurves.00000-09999}{Elliptic curve data, conductors below 10,000},
classes \(32\mathrm{a}\) and \(800\mathrm{a}\).

\bibitem{DP}
H.~G. Diamond and J.~Pintz,
\href{https://doi.org/10.5802/jtnb.687}{Oscillation of Mertens' product formula},
\emph{J. Th\'eor. Nombres Bordeaux} \textbf{21} (2009), 523--533.

\bibitem{Gold}
D.~Goldfeld, Sur les produits partiels eul\'eriens attach\'es aux courbes
elliptiques, \emph{C. R. Acad. Sci. Paris S\'er.~I Math.} \textbf{294}
(1982), 471--474.

\bibitem{KR}
J.~Kaczorowski and O.~Ramar\'e,
\href{https://doi.org/10.4064/aa106-3-6}{Almost periodicity of some error terms in prime number theory},
\emph{Acta Arith.} \textbf{106} (2003), 277--297.

\bibitem{KT}
I.~Kaneko and J.~Thorner,
\href{https://doi.org/10.5802/aif.3698}{Highly uniform prime number theorems},
\emph{Ann. Inst. Fourier} \textbf{75} (2025), 1901--1923.

\bibitem{KM}
W.~Kuo and M.~R. Murty,
\href{https://doi.org/10.4153/CJM-2005-014-0}{On a conjecture of Birch and Swinnerton-Dyer},
\emph{Canad. J. Math.} \textbf{57} (2005), 328--337.

\bibitem{Lam}
Y.~Lamzouri,
\href{https://doi.org/10.1142/S1793042116500068}{A bias in Mertens' product formula},
\emph{Int. J. Number Theory} \textbf{12} (2016), 97--109.

\bibitem{Littlewood}
J.~E. Littlewood, Sur la distribution des nombres premiers,
\emph{C. R. Acad. Sci. Paris} \textbf{158} (1914), 1869--1872.

\bibitem{MO}
Y.~Martin and K.~Ono,
\href{https://doi.org/10.1090/S0002-9939-97-03928-2}{Eta-quotients and elliptic curves},
\emph{Proc. Amer. Math. Soc.} \textbf{125} (1997), 3169--3176.

\bibitem{Rank}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/On-the-Birch-and-Swinnerton-Dyer-Conjecture-for-elliptic-curves-over-Q-December-19-2026/paper.pdf}{On the Birch and Swinnerton-Dyer conjecture for elliptic curves over \(\Q\)},
preprint, 19 December 2026.

\bibitem{RH}
OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-Riemann-hypothesis-for-elliptic-curves-over-Q-and-their-symmetric-powers-December-19-2026/paper.pdf}{The Riemann hypothesis for elliptic curves over \(\Q\) and their symmetric powers},
preprint, 19 December 2026.

\bibitem{Sheth}
A.~Sheth,
\href{https://doi.org/10.1093/imrn/rnaf214}{Euler product asymptotics for \(L\)-functions of elliptic curves},
\emph{Int. Math. Res. Not.} (2025), rnaf214.
Numbering follows \href{https://arxiv.org/abs/2312.05236v4}{arXiv:2312.05236v4}.

\bibitem{Suzuki}
M.~Suzuki,
\href{https://doi.org/10.1142/S1793042125500885}{Screw functions of Dirichlet series in the extended Selberg class},
\emph{Int. J. Number Theory} \textbf{21} (2025), 1815--1823.
Numbering follows \href{https://arxiv.org/abs/2209.12832v2}{arXiv:2209.12832v2}.

\bibitem{Tit}
T.~Titichetrakun,
\href{https://www.math.ubc.ca/~gerg/teaching/613-Winter2011/OscillationErrorTerms.pdf}{Oscillation of error terms. Littlewood's result},
MATH 613E notes, University of British Columbia, 2011.
\end{thebibliography}
\end{document}